\documentclass[a4paper,reqno,11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xurl,booktabs}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{tikz,capt-of}

\newtheorem{conjecture}{Conjecture}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\DeclareMathOperator{\meas}{meas}

\title[A metric conjecture of Waldschmidt]{A metric conjecture of Waldschmidt on the exponential graph}
\date{}
      
\author[Q.~Tang]{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P. R. China}
\email{tangquanyu827@gmail.com}

\author[L.~Wu]{Lei Wu}
\address{School of Mathematics, Sichuan University, Chengdu 610064, P. R. China}
\email{leiwu0829@163.com}

\author[S.~Xu]{Shenhao Xu}
\address{Technical College for the Deaf, Tianjin University of Technology, Tianjin, P. R. China}
\email{shenhaoxu7172@stud.tjut.edu.cn}


\begin{document}

\begin{abstract}
Waldschmidt conjectured that, for almost every $x\in\mathbb C^n$, there exists a constant $c>0$ such that, for all sufficiently large integers $D$ and all real numbers $\mu\ge D$, the distance in the maximum norm from $(x_1,\ldots,x_n,e^{x_1},\ldots,e^{x_n})$ to any algebraic tuple $\gamma$ of field degree at most $D$ and normalized logarithmic height at most $\mu$ is at least $\exp(-cD^{1/(2n)}\mu)$. Here the normalized logarithmic height is $d(\gamma)\max_j h(\gamma_j)$, where $d(\gamma)=[\mathbb Q(\gamma):\mathbb Q]$ and $h$ is the absolute logarithmic Weil height. We prove this conjecture with $c$ depending only on $n$.
\end{abstract}

\maketitle

\section{Introduction}

For an integer $n\ge1$, put
$\Phi(x)=(x_1,\ldots,x_n,e^{x_1},\ldots,e^{x_n})$ for $x\in\C^n$.
We call $\Phi(\C^n)$ the exponential graph.
Schanuel's conjecture predicts that at least $n$ coordinates of
$\Phi(x)$ are algebraically independent over $\Q$ whenever
$x_1,\ldots,x_n$ are linearly independent over $\Q$
\cite[Chapter~III, Historical Note]{lang}. For Lebesgue-almost every $x\in\C^n$, all $2n$ coordinates
of $\Phi(x)$ are algebraically independent over $\Q$.
This observation was already made in
\cite[Section~5.5]{waldschmidt-graz}; see also
\cite[Proposition~2.1]{waldschmidt-elliptic}.
Indeed, the coordinate functions and their exponentials
are algebraically independent over $\C$, the zero set
of a nonzero holomorphic function has Lebesgue measure zero,
and there are only countably many polynomials with rational
coefficients.
The metric question is how closely $\Phi(x)$ can be approximated by
algebraic tuples of growing degree and height.

Waldschmidt obtained early lower bounds for the simultaneous
algebraic approximation of a nonzero complex number and its
exponential \cite[Theorem~4.1]{waldschmidt-1978}. Nesterenko and Waldschmidt subsequently obtained explicit
lower bounds for
$|\theta-\beta|+|e^\theta-\alpha|$,
where $\theta$ is a nonzero complex number and
$\alpha,\beta$ are algebraic numbers
\cite[Theorem~1]{nesterenko-waldschmidt}. Roy and Waldschmidt obtained a simultaneous approximation
measure for the coordinates of $\Phi(x)$ under a quantitative
linear independence hypothesis on $x_1,\ldots,x_n$
\cite[Theorem~2.5]{roy-waldschmidt}. For almost every real number, Bugeaud obtained upper and lower
bounds on the scale $D\mu$ for the negative logarithm of the
best approximation error by real algebraic numbers, where
$D$ bounds the degree and $\mu$ bounds the product of the degree
and the absolute logarithmic height, with $D$ and $\mu/D$
sufficiently large \cite[Theorem~4]{bugeaud}.

Write $\Qbar$ for the algebraic closure of $\Q$ in $\C$ and $h$ for
the absolute logarithmic Weil height. For $\gamma\in\Qbar^{2n}$ let
$d(\gamma)=[\Q(\gamma):\Q]$ be the degree of the field generated by
its coordinates and set $h_{\max}(\gamma)=\max_j h(\gamma_j)$.
We use the maximum norm $\|z\|_\infty=\max_j|z_j|$.

Following Waldschmidt \cite[Section~2]{waldschmidt-graz},
we use $d(\gamma)h_{\max}(\gamma)$ as the height parameter.
This normalization was motivated by Roy's examples
showing limitations of conjectures on simultaneous
algebraic approximation \cite{roy-liouville}.
In his Graz article, Waldschmidt placed the exponential graph in the
setting of metric approximation on manifolds, where Kleinbock and
Margulis had obtained results for rational approximation
\cite{kleinbock-margulis}.
Waldschmidt proposed the following estimate
\cite[Section~5.5, Conjecture~4]{waldschmidt-graz} and restated it in
\cite[Conjecture~5.3]{waldschmidt-open}.

\begin{conjecture}\label{conj:waldschmidt}
Let $n$ be a positive integer. For Lebesgue-almost every $x\in\C^n$,
there are constants $c>0$ and $D_0\ge1$ such that, for every integer
$D\ge D_0$, every real $\mu\ge D$, and every $\gamma\in\Qbar^{2n}$
with $d(\gamma)\le D$ and
$d(\gamma)h_{\max}(\gamma)\le\mu$, one has
\[
  \|\Phi(x)-\gamma\|_\infty\ge \exp\bigl(-cD^{1/(2n)}\mu\bigr).
\]
\end{conjecture}

\begin{samepage}
We prove the conjecture and show that the constant $c$
can be chosen to depend only on $n$, as suggested by
Waldschmidt \cite[after Conjecture~5.3]{waldschmidt-open}. Our bound
uses the actual field degree and also holds for almost every real tuple.

\begin{theorem}\label{thm:main}
For each positive integer $n$ there is a constant $c_n>0$ with the
following property. Let $\mathbb F$ be either $\R$ or $\C$.
For Lebesgue-almost every
$x\in\mathbb F^n$ there is an integer $M_0(x)\ge1$ such that, for every
$\gamma\in\Qbar^{2n}$ and every real
$\mu\ge\max\{M_0(x),d(\gamma),d(\gamma)h_{\max}(\gamma)\}$, one has
\begin{equation}\label{eq:main}
  \|\Phi(x)-\gamma\|_\infty
  \ge \exp\bigl(-c_n d(\gamma)^{1/(2n)}\mu\bigr).
\end{equation}
\end{theorem}
\end{samepage}

Taking $D_0=M_0(x)$ gives Conjecture~\ref{conj:waldschmidt} from
\eqref{eq:main}. The exponent $1/(2n)$ corresponds to the transcendence degree
of $\Q(\Phi(x))$ over $\Q$ for almost every $x\in\C^n$.
The role of transcendence degree in simultaneous algebraic
approximation is also apparent in Massold's existence theorem
for algebraic approximants to non-algebraic points on
quasi-projective varieties over number fields
\cite[Theorem~1.2]{massold}.
Related Liouville-type inequalities valid at almost every
complex point of a projective variety over a number field
were established by Gasbarri \cite[Theorem~1.5]{gasbarri}.

Take an approximant whose last $n$ coordinates are nonzero, and let
$k$ be the least degree of a nonzero rational polynomial vanishing
on its Galois orbit. Translate the first $n$ coordinates of the
exponential graph and rescale its last $n$ coordinates to make it
pass through the approximant. Some relation of degree $k$ has a
nonzero first derivative along this graph at the approximant.
Otherwise the derivations along that graph would preserve the space
of relations of degree at most $k$, and all those relations would
vanish on a Zariski-dense set. Multiplying the chosen relation by
polynomials of degree at most $k-1$ yields a large rank for derivative
evaluation in degree at most $2k-1$. The product bound in Bombieri and
Vaaler's Siegel lemma supplies a small integral relation with a
nonzero first derivative. Liouville's inequality bounds the absolute
value of this derivative at the approximant from below. A sublevel
estimate and a count of the possible relations give the summable
bounds needed for Borel--Cantelli.

Section~\ref{sec:polynomials} constructs the auxiliary polynomial.
Section~\ref{sec:metric} proves the sublevel estimate and uses it to
complete the proof of Theorem~\ref{thm:main}.
Figure~\ref{fig:dependencies} shows where the lemmas enter the proof.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\tikzset{proof box/.style={draw, align=center, font=\small, inner sep=4pt,
                           minimum width=35mm}}
\begin{tikzpicture}
  \node[proof box] (rank) at (-2.15,2.3)
    {Rank of derivative evaluation\\Lemma~\ref{lem:rank}};
  \node[proof box] (polynomial) at (-2.15,1.15)
    {Small auxiliary polynomial\\Lemma~\ref{lem:polynomial}};
  \node[proof box] (sublevel) at (2.15,1.15)
    {Sublevel estimate\\Lemma~\ref{lem:sublevel}};
  \node[proof box] (metric) at (0,0)
    {Metric bound\\Theorem~\ref{thm:main}};
  \draw[->] (rank) -- (polynomial);
  \draw[->] (polynomial) -- (metric);
  \draw[->] (sublevel) -- (metric);
\end{tikzpicture}
\captionof{figure}{Dependencies in the proof of the metric bound.}
\label{fig:dependencies}
\end{minipage}
\end{center}

\subsection*{Formalization}
Theorem~\ref{thm:main} has been fully formalized in Lean~4,
with no axioms beyond the standard axioms of Lean.
The formalization is available in the accompanying
\href{https://github.com/QuanyuTang-alt/exponential-graph-metric-palomar}
{GitHub repository}.

\subsection*{Statement on AI usage}
The authors acknowledge the use of AI tools for
exploratory discussions and language refinement
during the preparation of this work. ChatGPT assisted
in developing certain technical arguments in the
proof of the main theorem. Codex and Doubao assisted with the Lean~4
formalization of the main theorem of this paper.

\section{Auxiliary polynomials}\label{sec:polynomials}

Put $m=2n$ and write $(X,Y)=(X_1,\ldots,X_n,Y_1,\ldots,Y_n)$ for the
polynomial variables. For each nonnegative integer $a$, let $\mathcal P_a$ be the
$\Q$-vector space of polynomials in these variables of total
degree at most $a$, and put $N_a=\binom{a+m}{m}$. For
$\gamma=(\beta,\alpha)\in\Qbar^n\times\Qbar^n$ write $K=\Q(\gamma)$
and $d=d(\gamma)$. Let $I_a(\gamma)$ be the kernel of
evaluation $\mathcal P_a\to K$ at $\gamma$. A polynomial with rational coefficients vanishes at $\gamma$
if and only if it vanishes at every Galois conjugate of $\gamma$.
Let $k=k(\gamma)$ be the least $a$ with $I_a(\gamma)\ne0$. This degree
exists since $N_a>d$ for large $a$, and $k\ge1$ since evaluation on
constants is injective. Put $\ell=2k-1$. Injectivity in degree $k-1$
and the binomial formula give
\begin{equation}\label{eq:degree}
  N_{k-1}\le d,\qquad k^m\le m!d,\qquad N_\ell\le 2^m N_{k-1}.
\end{equation}
The last inequality follows by comparing each factor in the two
binomial coefficients.

For $1\le i\le n$ define the derivation
$\xi_i=\partial/\partial X_i+Y_i\,\partial/\partial Y_i$.
The $\xi_i$ commute and preserve $\mathcal P_a$ for every $a$.

\begin{lemma}\label{lem:rank}
Suppose $\gamma=(\beta,\alpha)$ with $\alpha_i\ne0$ for every $i$.
There is an $i$ for which the $\Q$-linear map
\[
  I_\ell(\gamma)\longrightarrow K,\qquad P\longmapsto(\xi_i P)(\gamma)
\]
has rank at least $N_{k-1}$.
\end{lemma}

\begin{proof}
Consider the map
\[
  z\longmapsto
  \bigl(\beta_1+z_1,\ldots,\beta_n+z_n,
       \alpha_1e^{z_1},\ldots,\alpha_ne^{z_n}\bigr),\qquad z\in\C^n.
\]
Its image is Zariski dense in $\C^m$, meaning that no nonzero
complex polynomial vanishes on the whole image. Indeed, the functions
$t^a e^{bt}$ for nonnegative integers $a,b$ are linearly independent
over $\C$. In any putative relation, divide by $e^{bt}$ for the
largest $b$ with a nonzero polynomial coefficient and let
$t\to+\infty$ along the real axis. The terms with smaller $b$ tend to
zero, and the remaining nonzero polynomial cannot tend to zero.
In several variables, fix the first $n-1$ coordinates and apply this
argument in the last variable. Every coefficient of the relation
as a polynomial in $X_n,Y_n$ then vanishes on the graph in $n-1$
variables. Induction proves density for $\Phi(\C^n)$. Translation in
$X$ and nonzero scaling in $Y$ give the asserted density.

If $(\xi_iP)(\gamma)=0$ for every $P\in I_k(\gamma)$ and every $i$,
then each $\xi_i$ preserves $I_k(\gamma)$. By the chain rule, every
partial derivative at $z=0$ of the composition of $P$ with this
map is an evaluation at $\gamma$ of an iterate of the $\xi_i$
applied to $P$. All these evaluations vanish for $P\in I_k(\gamma)$,
as does the constant term. The composition is entire and hence
vanishes identically. Density forces $P=0$, contrary to
$I_k(\gamma)\ne0$. Choose $P_0\in
I_k(\gamma)$ and $i$ with $(\xi_iP_0)(\gamma)\ne0$. For each
$U\in\mathcal P_{k-1}$, the product $P_0U$ belongs to
$I_\ell(\gamma)$ and
\[
  (\xi_i(P_0U))(\gamma)=(\xi_iP_0)(\gamma)U(\gamma).
\]
Evaluation on $\mathcal P_{k-1}$ is injective. The image of the
displayed family therefore has dimension $N_{k-1}$.
\end{proof}

For a polynomial $P$, let $\|P\|_1$ denote the sum of
the absolute values of its coefficients.
For a number field $L$ and a place $v$ of $L$ lying over
a place $p$ of $\Q$, let $|\cdot|_v$ be the extension
of the standard absolute value $|\cdot|_p$ on $\Q$,
and put $n_v=[L_v:\Q_p]$, where $L_v$ and $\Q_p$
denote the corresponding completions.
With this convention, the absolute logarithmic Weil height is
\[
  h(a)=\frac{1}{[L:\Q]}
       \sum_v n_v\log\max\{1,|a|_v\},
  \qquad a\in L.
\]
See \cite[Sections~1.4--1.5]{bombieri-gubler},
where the weights $n_v/[L:\Q]$ are incorporated
into the normalization of the absolute values.

\begin{lemma}\label{lem:polynomial}
There is a constant $C>0$ depending only on $n$ with the following
property. Suppose $\gamma=(\beta,\alpha)\in\Qbar^m$ with
$\alpha_i\ne0$ for every $i$, and let $M\ge\max\{d,d h_{\max}(\gamma)\}$.
There are a polynomial $P\in I_\ell(\gamma)\cap\Z[X,Y]$ and an index
$1\le i\le n$ such that
\[
  (\xi_iP)(\gamma)\ne0,\qquad
  \log\|P\|_1\le C kM/d.
\]
\end{lemma}

\begin{proof}
Use the monomial basis of $\mathcal P_\ell$ to identify
$W=I_\ell(\gamma)$ with a subspace of $\Q^{N_\ell}$. Write $N=N_\ell$
and let $r$ be the codimension of $W$.
The annihilator of $W$ consists of the vectors $b\in\Q^N$ such that
$\sum_{j=1}^N b_j a_j=0$ for every $a\in W$.
Choose an integer matrix $\mathcal A$ whose rows form a rational
basis of this annihilator, and divide its vector of maximal minors
by their positive greatest common divisor to obtain an integral
vector $w$ whose coordinates have greatest common divisor~$1$.
Write $\|w\|_2$ for its Euclidean norm. By Cauchy--Binet and the product form of Siegel's lemma
\cite[Theorem~2]{bombieri-vaaler}, there is a rational basis of $W$
consisting of integer vectors $\mathbf a_1,\ldots,\mathbf a_{N-r}$
with $\prod_{j=1}^{N-r}\|\mathbf a_j\|_\infty\le\|w\|_2$.

To estimate $\|w\|_2$, take a normal closure $L$ of $K$ over $\Q$.
For each embedding $\sigma:K\hookrightarrow L$, form the row
$u_\sigma=\bigl((\sigma\gamma)^\nu\bigr)_{|\nu|\le\ell}$,
where $\sigma\gamma=(\sigma(\gamma_1),\ldots,\sigma(\gamma_m))$.
These rows span the annihilator of $W$ over $L$, since
$K\otimes_\Q L\simeq\prod_{\sigma:K\hookrightarrow L}L$.
Here $z^\nu=\prod_j z_j^{\nu_j}$ and $|\nu|=\sum_j\nu_j$ for a
multi-index $\nu$ of nonnegative integers. Choose $r$ rows
$u_1,\ldots,u_r$ that are linearly independent over $L$. Their exterior product is a nonzero scalar
multiple of $w$. On the exterior coordinates use the Euclidean norm
$\|\cdot\|_v$ at archimedean places and the maximum norm $\|\cdot\|_v$
at finite places. The latter norms of $w$ are all $1$ because its coordinates are
relatively prime integers.
The product formula applied to the scalar multiple gives
\[
  \log\|w\|_2=\frac{1}{[L:\Q]}\sum_v n_v
                 \log\|u_1\wedge\cdots\wedge u_r\|_v.
\]

At every place $v$ the entries of $u_\sigma$ satisfy
\[
  |(\sigma\gamma)^\nu|_v
  \le \prod_{j=1}^m\max\{1,|\sigma\gamma_j|_v\}^{\ell}
  \qquad (|\nu|\le\ell).
\]
At archimedean places the Euclidean norm is at most $\sqrt N$
times this bound.
Hadamard's inequality, the ultrametric determinant bound, and the
local formula for the absolute logarithmic Weil height give
\begin{equation}\label{eq:product}
  \sum_{j=1}^{N-r}\log\|\mathbf a_j\|_\infty
  \le \log\|w\|_2
  \le \frac r2\log N+r\ell\sum_{j=1}^m h(\gamma_j).
\end{equation}
Here the local sum for a conjugate $\sigma\gamma_j$ equals
$h(\gamma_j)$ by Galois invariance.

For the index $i$ in Lemma~\ref{lem:rank}, at least $N_{k-1}$ of these
basis vectors give polynomials with $(\xi_iP)(\gamma)\ne0$:
their images span a space of dimension at least $N_{k-1}$.
All summands on the left of \eqref{eq:product} are nonnegative.
Taking one of the indicated basis vectors with least maximum norm
and using $\|P\|_1\le N\|\mathbf a_j\|_\infty$ gives
\[
  \log\|P\|_1
  \le \log N+\frac{r}{N_{k-1}}
             \left(\frac12\log N+\ell\sum_{j=1}^m h(\gamma_j)\right).
\]
By \eqref{eq:degree}, $r/N_{k-1}\le2^m$. Since $\ell\le2k$,
$N_\ell\le(2k+m)^m$, and $h(\gamma_j)\le M/d$ with $M/d\ge1$,
the last display is at most $C kM/d$.
\end{proof}

We record a lower bound for the value of the derivative. On
polynomials of degree at most $\ell$ we have
$\|\xi_i P\|_1\le\ell\|P\|_1$ by applying $\xi_i$ to each monomial.
For $P$ from Lemma~\ref{lem:polynomial} put $Q=\xi_iP$. Its coefficient
norm satisfies $\log\|Q\|_1\le C kM/d$ with $C$ enlarged, since
$M/d\ge1$ and $\log\ell\le2k$.
The standard polynomial evaluation inequality
\cite[Lemma~1.5]{roy-waldschmidt} gives
$h(Q(\gamma))\le\log\|Q\|_1+\ell\sum_{j=1}^m h(\gamma_j)$.
Indeed, the coefficient norm contributes at archimedean places,
and at finite places the integer coefficients have absolute value
at most $1$. Since $Q(\gamma)\in K^\times$, the chosen embedding of
$K$ in $\C$ gives $-\log|Q(\gamma)|\le d h(Q(\gamma))$, by the
product formula and $h(1/Q(\gamma))=h(Q(\gamma))$. Thus there is a
constant $C_1$ depending only on $n$ such that
\begin{equation}\label{eq:liouville}
  |Q(\gamma)|\ge\exp(-C_1 kM).
\end{equation}

\section{Sublevel estimates and the main theorem}\label{sec:metric}

Throughout this section, let $\mathbb F$ be either $\R$ or $\C$.
For $R\ge1$, let $B_R$ be the closed Euclidean ball of radius
$R$ centered at the origin in $\mathbb F^n$.
We regard $\mathbb F^n$ as a real Euclidean space and write
$\meas$ for its Lebesgue measure.
For the $i$th standard coordinate vector $e_i$, write
$\partial_i F$ for differentiation along the real lines
$x+te_i$, with $t\in\R$.

\begin{lemma}\label{lem:sublevel}
Let $F$ be a complex-valued function of class $C^2$
in real coordinates on a neighborhood of $B_R$.
If $|\partial_i^2 F|\le L$ on $B_R$ with $L>0$, then for
$\eta,\lambda>0$,
\[
  \meas\{x\in B_R: |F(x)|\le\eta,\ |\partial_i F(x)|\ge\lambda\}
  \le C_{n,R}(1+L/\lambda)\eta/\lambda,
\]
where $C_{n,R}$ depends only on $n$ and $R$.
\end{lemma}

\begin{proof}
Slice the ball by real lines parallel to $e_i$. Each slice is an
interval of length at most $2R$, which can be covered by at most
$1+8RL/\lambda$ intervals of length at most $\lambda/(4L)$.
On any such interval meeting the set in the lemma, either the real
or the imaginary part of $\partial_iF$ has absolute value at least
$\lambda/\sqrt2$ at a point of that set. The bound on
$|\partial_i^2F|$ keeps that same component of the derivative of
one sign and of absolute value at least $\lambda/4$ throughout the
interval. The mean value theorem then bounds the length of the
portion where $|F|\le\eta$ by $8\eta/\lambda$. This is the
first-derivative case of the sublevel estimate
\cite[Lemma~1.2]{carbery-christ-wright}.
The bound on each line is therefore $8(1+8RL/\lambda)\eta/\lambda$.
Fubini's theorem integrates it over the orthogonal projection of
$B_R$ onto the hyperplane perpendicular to $e_i$.
\end{proof}

We now prove Theorem~\ref{thm:main}.

\begin{proof}
Fix an integer $R\ge1$. For integers $k\ge1$ and $M\ge R+1$, set
$s=kM$ and $\ell=2k-1$. Given $A\ge1$, let $E_{k,M}$ be the set of
points $x\in B_R$ admitting a tuple $\gamma\in\Qbar^m$ with
$k(\gamma)=k$, $d(\gamma)\le M$, $d(\gamma)h_{\max}(\gamma)\le M$,
and
\begin{equation}\label{eq:close}
  \|\Phi(x)-\gamma\|_\infty<e^{-As}.
\end{equation}
These sets are measurable by countability of $\Qbar^m$.
Since $|e^{x_i}|\ge e^{-R}$ on $B_R$, \eqref{eq:close} ensures that
the last $n$ coordinates of $\gamma$ are nonzero. It also puts
$\Phi(x)$ and $\gamma$ in the closed polydisc of radius
$U_R=e^R+1$ in the maximum norm.

By \eqref{eq:degree}, we have $N_\ell\le2^m d(\gamma)$.
Thus Lemma~\ref{lem:polynomial}, with $C_2=2^m C$, shows that each
such $\gamma$ supplies a polynomial $P$ of degree at most $\ell$ and an
index $i$ with $P(\gamma)=0$, with \eqref{eq:liouville} for
$Q=\xi_iP$, and with
\begin{equation}\label{eq:coefficient}
  \log\|P\|_1\le C_2 s/N_\ell,\qquad N_\ell\le 2^m M,
\end{equation}
where $C_2$ depends only on $n$. For any nonzero integer polynomial
of degree at most $\ell$ satisfying the coefficient bound in
\eqref{eq:coefficient}, let $F_P=P\circ\Phi$. The chain rule gives
$\partial_i F_P=(\xi_iP)\circ\Phi$ and
$\partial_i^2 F_P=(\xi_i^2P)\circ\Phi$.
On the polydisc, the Lipschitz constants of $P$ and $\xi_iP$ for
the maximum norm, and the supremum of $|\xi_i^2P|$, are at most
$\ell^2 U_R^\ell\|P\|_1$. For a monomial $z^\nu$ of positive degree
the Lipschitz bound follows by expanding $z^\nu-w^\nu$ one factor
at a time, giving the constant $|\nu|U_R^{|\nu|-1}$.
Since $\log U_R\le R+1\le M$, all three bounds are at most $e^{Bs}$
for a constant $B$ depending only on $n$. Enlarge $B$ to be at least
$C_1$ in \eqref{eq:liouville}.

For $x\in E_{k,M}$ use the chosen $P$ and $i$. By \eqref{eq:close},
the Lipschitz bounds, and \eqref{eq:liouville}, if $A\ge2B+1$ then
\begin{equation}\label{eq:event}
  |F_P(x)|\le e^{-(A-B)s},\qquad
  |\partial_i F_P(x)|\ge\tfrac12 e^{-Bs}.
\end{equation}
For fixed $P,i$ the bound on $\partial_i^2 F_P$ and
Lemma~\ref{lem:sublevel} bound the measure of \eqref{eq:event} by
$C_{n,R}e^{-(A-4B)s}$.

If $N_\ell>2^mM$, then $E_{k,M}$ is empty. Otherwise the number of
integer polynomials satisfying the coefficient bound in
\eqref{eq:coefficient} is at most
\[
  \bigl(2e^{C_2s/N_\ell}+1\bigr)^{N_\ell}
  \le \exp\bigl((C_2+2^m\log 3)s\bigr),
\]
since $N_\ell\le2^mM\le 2^m s$. Summing over these polynomials and
over $1\le i\le n$ gives
$\meas(E_{k,M})\le C_{n,R}e^{-2kM}$ if, in addition to
$A\ge2B+1$, we choose $A$ so that
$A-4B-C_2-2^m\log 3\ge2$.
This choice depends only on $n$.

The bounds are summable over $k\ge1$ and $M\ge R+1$.
By the first Borel--Cantelli lemma, almost every $x\in B_R$ belongs
to only finitely many of the sets $E_{k,M}$.
For such an $x$, choose an integer $M_0(x)\ge R+1$ larger than
every $M$ for which $x\in E_{k,M}$ for some $k$.
Then $x\notin E_{k,M}$ for all $k\ge1$ and $M\ge M_0(x)$.
For $\gamma$ and $\mu$ as in the theorem take $k=k(\gamma)$ and
$M=\lceil\mu\rceil\le2\mu$. Exclusion from $E_{k,M}$ and
\eqref{eq:degree} give
\[
  \|\Phi(x)-\gamma\|_\infty\ge e^{-AkM}
  \ge \exp\bigl(-2A(m!)^{1/m}d(\gamma)^{1/m}\mu\bigr),
\]
which is \eqref{eq:main} with $c_n=2A(m!)^{1/m}$.
The integer-radius balls exhaust $\mathbb F^n$.
Their exceptional sets have a countable union of measure zero,
and $A$ is independent of $R$. This proves the assertion on
$\mathbb F^n$ for both choices of $\mathbb F$.
\end{proof}

\section*{Acknowledgments}
The authors thank Haochen Tu for his assistance with the literature search.

\end{document}